\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Pressure on short prescribed edges]{Uniform edge pressure for fine lists of prescribed spatial lengths}
\begin{abstract}
For a spatial tree maximizing convex hull volume at
prescribed edge lengths of sum one, we bound the pressure
on each edge of length $l$ below by $3W/(1+2l)$, where
$W$ is six times the volume. As the longest length tends
to zero, the pressures converge uniformly to three times
the continuum optimum in the same normalization. The
smallest lengths need no relative lower bound. Eventually
every optimizing endpoint tree has at most thirteen leaves.
Near a limiting helix it has only two and its directions
converge uniformly. For the separate problem restricted
to paths we obtain a common positive chordwise speed for
all sufficiently fine optimal lists.
\end{abstract}
\maketitle
\section{The two models}
Consider positive lengths $l_1,\ldots,l_n$ of sum one,
$n\ge3$, and put $h=\max l_i$. Use one of these classes
throughout each optimization:
\begin{enumerate}
\item arbitrary abstract trees with the prescribed
straight edges in space, allowing intersections,
\item polygonal paths in space, allowing any permutation
of the prescribed steps.
\end{enumerate}
Let $W$ be the largest sixfold hull volume in the chosen
class. The maximum exists by compactness after anchoring
and is positive by using three independent steps.
The first value equals that for connected systems of
segments by sliding contacts to ends \cite{Short}.
The second class does not impose convexity. Thus the
distinction matters for Gori's problem \cite{K}.

Use $M$ for the corresponding continuum maximum of
sixfold hull volume, over compact connected sets of
Hausdorff length at most one in the first model, and
over paths of traversal length at most one in the second.
In both cases $M\ge1/(3\sqrt3\pi)$ by the helix.

Orient every edge and write its vector as $l_i u_i$
with $|u_i|=1$. Triangulate the boundary of an optimal
hull with extreme vertices and choose a tree label at
each such vertex. The outward sum of determinants of
triangle vertices has value $W$. Its gradient $g_i$
in the edge vector variable is called the edge force.

\begin{theorem}\label{edge}
For every choice above $g_i=p_i u_i$ and
\[
   \frac{3W}{1+2l_i}\le p_i\le
            3M+4Mt+\frac{M-W}{t}\qquad(0<t\le1).
\]
As $h\to0$, $W\to M$ and $\max_i|p_i-3M|\to0$.
\end{theorem}

\section{Contraction and reinsertion}
For a single edge change by $v$, one component translates
by $v$ and the other stays fixed, up to an overall
translation. The resulting volume in our normalization
is at least $W+g_i\cdot v$. Indeed volume is convex
on this line by the fibre argument, and the triangulation
gives a local lower support by coning to a fixed interior
point as in \cite{Leaves}. The signed volume of the
deformed cones is affine for this change. Thus optimality
on the edge sphere forces $g_i=p_i u_i$, $p_i\ge0$.

Contract edge $i$ of length $l$ and denote the resulting
sixfold volume by $V$. We have $V\ge W-lp_i$. If
$V>0$, triangulate the contracted hull. Among the
remaining edges some radial derivative $g$ of the new
determinant sum is at least $3V/(1-l)$ by homogeneity,
since the weighted sum with weights the lengths is $3V$.
Lengthen this edge by $l$, splitting the result back into
the original edge and the recovered segment. This is
admissible in both classes, and the same single-edge
support gives $W\ge V+lg$. Hence
\[
        (1+2l)V\le(1-l)W,\qquad (1+2l)p_i\ge3W .
\]
The first inequality is automatic for $V=0$, and the
second still follows. In particular contraction strictly
decreases volume. For the upper bound extend the original
edge by $t$. Then $W+tp_i\le M(1+t)^3$ by scaling,
which gives the claim.

To see $W\to M$, approximate an optimal path by walking
in steps of the given arclengths, aiming each segment
along the corresponding chord and choosing an arbitrary
direction for a zero chord. The sum of the differences
between prescribed lengths and chord lengths tends to
zero by rectifiability. This holds on any sequence of
partitions of vanishing mesh, by inserting the finitely
many points of a fixed near-optimal partition at cost
at most twice the mesh per point. Consequently all
position errors tend to zero. For connected sets use
the optimal tree of at most five rectifiable arcs from
\cite{Leaves}. Allocate consecutive blocks of the list
to the arcs, rounding cumulative lengths within $h$.
For small mesh every positive arc gets a nonempty block.
Partition each arc in the proportions of its block,
using the original prescribed lengths for the actual
steps. The additional sum of absolute errors per arc
is at most $2h$. Construct outwards from a root, so
errors accumulate over only finitely many arcs.
Hausdorff convergence gives the volume convergence.
Letting first the mesh and then $t$ tend to zero proves
Theorem~\ref{edge}.

\section{Leaves and turns}
Let $N$ be the number of leaves and $J$ the sum of
$|u_{\rm in}-u_{\rm out}|$ over vertices of degree two,
orienting the incident edges successively there.
\begin{theorem}
In both models
\[
                   N+J\le\frac{\sqrt6(1+2h)}{3W}.
\]
In particular $N\le13$ for all sufficiently fine lists.
Every optimal endpoint tree in the first model is
embedded.
\end{theorem}
\begin{proof}
The gradient with respect to an individual vertex
position is the sum of twice incident triangle areas
times outward normals, as in \cite{Leaves}. The sum
of the norms is at most $6S$ for surface area $S$.
In edge coordinates the same gradient at a leaf has
norm $p_i$, and at degree two it has norm
$|p_i u_i-p_j u_j|$ for consecutive orientations.
This is at least $\min(p_i,p_j)|u_i-u_j|$ by squaring.
Theorem~\ref{edge} and the surface bound $S\le1/\sqrt6$
of \cite{Leaves} prove the estimate. For clarity, that
bound follows by growing the tree edge by edge in each
planar projection and averaging, giving
$S\le\sum_{i<j}l_i l_j|u_i\times u_j|$. Cauchy--Schwarz
on independent length-weighted directions gives at most
$\tfrac12\sqrt{1-\operatorname{tr}(C^2)}$ for
$C=\sum l_i u_i u_i^t$ of trace one.
Eventually $3W/(1+2h)>9/50$ by the helical lower bound
and Theorem~\ref{edge}, so $N<14$.

In the tree class the reattachments of \cite{Cuts}
now apply without an assumption of strict violation.
For an edge $[a,b]$ oriented along $u_i$, reattach the
translated component of $b$ at a vertex $x$ on the
$a$ side, keeping the edge vector. The translation
$x-a$ has nonpositive scalar product with $u_i$ by
the supporting inequality and $p_i>0$. Similarly
$(y-b)\cdot u_i\ge0$ for every vertex on the $b$
side. Thus the two components lie in disjoint closed
half-spaces separated by the open slab of the edge.
Its interior misses every other edge. Distinct vertex
labels are separated by any edge between them on the
abstract tree. This proves embeddedness.
\end{proof}

\section{Paths and limiting directions}
\begin{theorem}
For some $h_0,\rho>0$, every maximizing path in the
second model with $h<h_0$ satisfies
\[
                      u_i\cdot D\ge\rho
\]
for every forward edge, where $D$ is the endpoint
displacement. In particular it is an injective graph.
\end{theorem}
\begin{proof}
Anchor at zero and take any sequence with mesh tending
to zero and any marked edges. Uniform subsequential
limits of unit speed paths maximize by
Theorem~\ref{edge} and still have unit speed by scaling.
Take limits of the marked starting parameters and
directions, say $s,u$. Translating the part after the
marked edge by $v$ gives a lower bound $W+p_i u_i\cdot v$,
using just the hull of the two components. The connector
between them adds no hull volume. In the limit this is
the cut translation inequality $G(v)\ge M+3M u\cdot v$
of \cite{Four}, even if $s$ is an endpoint. The uniform
positive bound there proves the result by contradiction,
taking half that bound as $\rho$.
\end{proof}

\begin{theorem}\label{helix}
Suppose optimal endpoint trees in the first model with
$h\to0$ converge in Hausdorff distance to a unit length
one-turn helix of pitch angle $\arcsin(1/\sqrt3)$.
Eventually they are paths. After orienting consistently,
their unit speed parametrizations converge uniformly
to the helix and their forward edge directions converge
uniformly to its tangent at the corresponding starting
parameters. The direction conclusion holds also in the
second model under the same convergence hypothesis.
\end{theorem}
\begin{proof}
Write $H$ for the limiting helix with parametrization
$r$ and tangent $\tau$. The hypothesis forces
$M=W(H)$, where here $W(H)$ denotes sixfold volume.
As in \cite{Haus}, put mass twice the area of each
triangle at each of its vertices paired with the
outward normal. The limiting measure is unique, with
spatial atoms only at the two ends of $H$. At each
end a submeasure of the corresponding restriction with
vector integral of norm $3M$ must be the entire
restriction, by the endpoint estimate in \cite{V,Haus}.
These statements use the same normalization after
scaling the reference length to one.

Each leaf carries a measure with vector of norm $p_i$.
If three leaves persist, take simultaneous subsequential
limits of their positions and measures. Each limit
measure is dominated by the total limit, is concentrated
at one spatial point and has vector of norm $3M$ by
Theorem~\ref{edge}. Two would exhaust the same endpoint
restriction, whereas their sum is dominated by it.
This is impossible. Hence there are just two leaves.

For either path model any subsequential uniform limit
of the arclength parametrizations covers $H$ with speed
at most one. The arclength coordinate along $H$ must
then have total variation at most one (use lengths of
subarcs between successive visited points), and its
range is $[0,1]$. It is therefore the identity or its
reversal. Orient to obtain convergence to $r$.

Mark an arbitrary forward edge and take a limit $s$ of
its starting times and $u$ of its directions. The total
vector on the suffix after the edge is $p_i u_i$.
For interior $s$ this converges to $3M\tau(s)$ by the
tail formula of \cite{Haus}, since there is no spatial
atom at $r(s)$ and the parameters converge uniformly
under the inverse of the limiting embedding, in the
sense that a convergent sequence of vertex positions
determines its limiting label time. At $s=1$ the suffix
limit measure is dominated by the terminal restriction
and has full vector norm, hence is that restriction.
At $s=0$ use the prefix with opposite sign. Thus
$u=\tau(s)$ in every case, proving uniform convergence.
\end{proof}

The hypothesis of Theorem~\ref{helix} is substantial.
We have not identified the unrestricted continuum
maximizers, and uniform convergence of directions alone
does not determine the signs of all small consecutive
triple determinants.

\texttt{Item20FinePressure.lean} checks the contraction,
extension, variation and leaf inequalities. The limiting
and geometric arguments are written proofs.

\end{document}